\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,enumitem,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,pdfauthor={Santiago Pineda Montoya},bookmarksnumbered=true,pdflang={en}]{hyperref}
\newcommand{\namedref}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\newtheorem{central}{Theorem}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ord}{\operatorname{ord}}

\allowdisplaybreaks[3]
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 16, 2026}
\title[Two-label Witt jets]{Optimal degree for two-label Witt jets beyond the first differing slot}
\hypersetup{pdftitle={Optimal degree for two-label Witt jets beyond the first differing slot},bookmarksdepth=2}
\subjclass[2020]{Primary 13F35, 13H10. Secondary 11C08, 94B35.}
\keywords{Witt vectors, Hermite interpolation, Hamming balls, strong Lefschetz property}
\numberwithin{equation}{section}
\newcommand{\ca}{\operatorname{ca}}
\newcommand{\sm}{\operatorname{sm}}
\newcommand{\kk}{\mathbb F_p}
\newcommand{\VV}{\mathcal V}
\newcommand{\EE}{\mathcal E}
\newcommand{\GG}{\mathcal G}
\newcommand{\LL}{\mathcal L}
\newcommand{\BB}{\mathcal B}

\begin{document}
\begin{abstract}
We study the least degree of a linear decoder for two labelled families of
Witt jets in characteristic \(p\). The two probe systems are individually
solvable and incompatible. Let \(m\) be one plus the sum of the two error
budgets. If all \(n\) channels first distinguish their centres in the
last slot of weight \(P\), put \(u=\lfloor A/P\rfloor\) for a common
test aperture \(A\). A decoder exists precisely when at least \(m\)
channel cutoffs reach \(A+(u+1)P\) in central units. When all do,
\(n\ge m\) and \(p>\max(2u,m-1)\), the minimum excess over the total test
budget, in units of that slot, is \(m+u\max(0,2m-n)\).
We prove a version for unequal apertures, earlier distinguishing slots
subject to a next-slot bound, and matched prices. For \(n=m\) we give the
weighted optimum in every characteristic. For two channels with
no errors we also compute the extra cost when the sum of the
two jet orders reaches the characteristic, provided each is below it
and both distinguishing slots are last. Interpolation on pairs of
rectangular jets gives the upper bounds. Coefficient functionals with
adjustable orders give the matching obstructions. The results concern
local decoding. Separately, for translation after a prime-to-$p$
power we determine all linear losses in the individual Witt slots
by finitely many inequalities, including at small primes.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}
The robust decoder in OpenAI's arithmetic construction recovers a list of
prescribed coordinates even on inputs whose corrupted positions are
unknown \cite[\S6.3, Lemma~6.3, pp.~30--31]{oa}. The requested list
includes coordinates of the corrupted inputs themselves. The decoder's degree
controls how many polynomial coordinates the construction uses.

For two labels, the preprint of GPT-6.3 Astra, contributed by
Floris Alderliefste \cite[Theorems~1--2, pp.~2--7]{jets}, determines
the least degree when each test has weight strictly below that of
the first slot distinguishing the two centres in its channel.
The boundary example in \cite[p.~7]{jets} already gives degree \(12\)
where extending the formula would give \(8\).

We ask how much it costs to recover every test once the tests can
themselves see a distinguishing slot. A channel may require a large
individual cutoff even when pairing it with another channel makes
their extra total degree small. The key is to interpolate a separate
polynomial for each requested test. On the lower-bound side one can
vary the coefficients extracted at both labels to charge part of the
degree to the test and part to separation.

\subsection{Coordinates and the decoding problem}\label{sec:model}
Let \(p\) be a prime, \(s\ge2\) an integer and \(n\ge1\) the number of
channels. Write \([h]=\{1,\ldots,h\}\) for positive integers \(h\). We use formal polynomials over
\(\kk\) and tensor products over this field. There is no identification
of polynomials inducing the same function on the finite field.
For a commutative \(\kk\)-algebra \(\mathcal R\), the length-\(s\)
\(p\)-typical Witt ring \(W_s(\mathcal R)\) has underlying set
\(\mathcal R^s\). The slots are indexed from zero. Its addition,
negation and multiplication are the integral polynomial laws making
the ghost coordinates
\[
 \mathsf w_r(X)=\sum_{\nu=0}^r p^\nu X_\nu^{p^{r-\nu}},
 \qquad 0\le r<s,
\]
operate componentwise before reduction modulo \(p\).
Lemma~\ref{lem:action} includes the construction, following
\cite[Lemma~1 and Proposition~2, pp.~1--2, and p.~6]{hess}.
Let \(U(\mathcal R)\) be the upper unitriangular group of size \(s+1\)
over \(W_s(\mathcal R)\). We omit the coefficient algebra when
describing coordinates. An entry in position \((i,i+e)\) above the
diagonal has step \(e\).
Let \(\LL\) consist of matrices with slots \(r\ge e\) zero in each
such entry, and \(H\) those with slots \(r<e\) zero. Write \(N(g)\)
for the unique low factor \(L\in\LL\) in \(g=Lh,\ h\in H\).
Lemma~\ref{lem:action} proves this assertion. The central embedding
is \(\iota(y)=1+y e_{1,s+1}\), with \(e_{i,j}\) the matrix unit.

In the polynomial ring in the free slots of \(L\), define two additive
monomial weights by assigning to a slot of index \(r\) and step \(e\)
the small weight \(\sm=p^r\) and the Carnot weight \(\ca=ep^r\).
A polynomial satisfies a weight bound when every monomial with
nonzero coefficient does. A matrix satisfies it entrywise.
Use a separate copy of this ring in each channel, with weights
\(\sm_j,\ca_j\) counting only the variables in channel \(j\).
For \(1\le j\le n\) fix integer cutoffs \(A_j\ge0\), \(C_j\ge sA_j\).
Let \(\Omega_j\) be the monomials of Carnot weight at most \(C_j\),
and \(\BB_j\) those of small weight at most the aperture \(A_j\).
Thus \(\BB_j\subseteq\Omega_j\).
Put \(\mathcal P_j=\operatorname{span}_{\kk}\Omega_j\).
Its linear dual is \(V_j=\mathcal P_j^\vee\), with coordinate map
\(\pi_j:V_j\to\kk^{\BB_j}\) given by \(v\mapsto(v(M))_{M\in\BB_j}\).
For \(g\in U(\kk)\), the packet \(V_{j,g}\subseteq V_j\) is spanned by
\[
 f\longmapsto [\delta^I] f(N(g\delta)),\qquad
 \delta\in\LL,\quad\delta^I\in\BB_j .
\]
Here \(\delta\) has independent indeterminate low slots. The symbol
\([\delta^I]\) extracts the coefficient of the monomial of exponent
vector \(I\). These coefficients are the jets used below, including
when an exponent reaches \(p\).

Take two labels \(i=0,1\), masks \(\mu_j\in U(\kk)\) and distinct
centres \(y_{0j},y_{1j}\in W_s(\kk)\) in each channel. Put
\(g_{ij}=\mu_j\iota(y_{ij})\), and fix nonnegative integers
\(t_0=a,\ t_1=b\). The following definitions use the packet and probe formulation of
\cite[\S\S3--4, pp.~4--5]{jets}, based on \cite[\S6]{oa}. Write
\[
 \VV=\bigotimes_{j=1}^nV_j,\quad \pi=\bigotimes_j\pi_j,\quad
 \GG_i=\sum_{\substack{J\subseteq[n]\\|J|\le t_i}}
 \bigotimes_{j=1}^n V_{ij}(J),\qquad
 V_{ij}(J)=
 \begin{cases}
 V_j& j\in J,\\ V_{j,g_{ij}}& j\notin J.
 \end{cases}
\]
The positions in \(J\) will be called arbitrary. Fix positive
integers \(d,d_{\rm pr},c\), probes \(S_{i\ell}\in\kk^{d_{\rm pr}\times d}\),
\(1\le\ell\le c\), and a target \(i_*\in\{0,1\}\).
A decoder is a linear map
\[
 D:\VV\otimes\kk^{d_{\rm pr}}\longrightarrow
 \Big(\bigotimes_j\kk^{\BB_j}\Big)\otimes\kk^d
\]
such that, for all \(x\in\kk^d\),
\begin{align}
 D(v\otimes(S_{i1}-S_{i\ell})x)&=0
 &&(v\in\GG_i,\ i=0,1,\ 1\le\ell\le c),\label{eq:diff}\\
 D(v\otimes S_{i_*1}x)&=\pi(v)\otimes x
 &&(v\in\GG_{i_*}).\label{eq:recover}
\end{align}
In particular all arbitrary positions still contribute their tests.

Let \(\EE_i\) consist of \(B\in\kk^{d\times d_{\rm pr}}\) satisfying
\(B(S_{i1}-S_{i\ell})=0\) for every \(\ell\), with the additional
condition \(BS_{i1}=I_d\) at the target only.
The two-label results address the case in which
\begin{equation}\label{eq:probes}
 \EE_0\ne\varnothing,\qquad \EE_1\ne\varnothing,\qquad
 \EE_0\cap\EE_1=\varnothing .
\end{equation}
The other cases are elementary \cite[p.~5]{jets}. A tensor of
constant-coefficient packet functionals evaluates the constant
test to one at either prescribed label. Applying the output for
this test to that tensor would produce a member of the corresponding
\(\EE_i\). Thus an empty space prevents decoding. If both spaces
contain \(B\), then \(\pi\otimes B\) satisfies the two identities
by the defining matrix equations.

A test \(M=\prod_j M_j,\ M_j\in\BB_j\), indexes a row of \(D\),
represented by a \(d\times d_{\rm pr}\) polynomial matrix \(D_M\) supported
on products from \(\prod_j\Omega_j\). For \(v\in\VV\) and \(z\in\kk^{d_{\rm pr}}\), the row applied to
\(v\otimes z\) is \(\langle v,D_M\rangle z\), pairing entrywise.
For positive real prices \(\rho_j\) let \(d_\rho(D)\) be the largest
\(\sum_j\rho_j\ca(\nu_j)\) over monomials \(\prod_j\nu_j\)
occurring in any entry of any row. Write \(d_1\) for unit prices.

\subsection{Main results}\label{sec:main}
Let \(r_j\) be the first nonzero slot of \(y_{1j}-y_{0j}\).
Set
\[
 m=a+b+1,\qquad P_j=p^{r_j},\qquad
 A_j=u_jP_j+R_j,\qquad 0\le R_j<P_j,
 \qquad L_j^*=A_j+(u_j+1)P_j.
\]
Here \(u_j,R_j\) are integers. We make one assumption on the
location of the next slot in each channel,
\begin{equation}\label{eq:slot}
 r_j=s-1\quad\text{or}\quad L_j^*\le pP_j.
\end{equation}
Thus the last slot permits any aperture. For an earlier slot
the next weight is at least \(L_j^*\).
Call \(j\) eligible if \(C_j\ge s L_j^*\).
Write \(z_{(1)}\le\cdots\le z_{(n)}\) for the increasing rearrangement
of any list \(z_1,\ldots,z_n\), with ties resolved arbitrarily.
Use \(x_+=\max(x,0)\) and set empty sums to zero.
For a price vector \(\rho=(\rho_j)_j\), put
\[
 B_\rho=\sum_{j=1}^n\rho_jA_j,\qquad
 w_j=\rho_j(u_j+1)P_j,
\]
\[
 k=\max\left\{h:a+1\le h\le m,\quad
 \binom{h-1}{a}\not\equiv0\pmod p\right\}.
\]
The set contains \(a+1\). The integer \(k\) is the Boolean degree
from \cite[Theorem~1, pp.~2--3]{jets}. In particular \(k=m\) if
\(p>m-1\), since then all factorials in \(\binom{m-1}a\) are units.
The largest price-weighted Carnot degree of the tests is \(sB_\rho\).
It is attained by taking the power \(A_j\) of the central base slot
in each channel. We call the difference \(d_\rho(D)-sB_\rho\) the
excess of a decoder.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Notation & Meaning in the degree formulas\\
\midrule
\(A_j,C_j\) & Small test weight and Carnot cutoff in channel \(j\)\\
\(P_j,u_j,R_j\) & Distinguishing weight, quotient and remainder of \(A_j\)\\
\(sL_j^*\) & Individual cost threshold for eligibility\\
\(m,k\) & Required channel count and Boolean degree\\
\(sB_\rho,s w_j\) & Total test cost and extra cost for a singleton\\
\bottomrule
\end{tabular}
\end{center}

\begin{central}[Feasibility]\label{thm:A}
For the two-label model with distinct centres in each channel,
assume \eqref{eq:probes} and \eqref{eq:slot}. In every characteristic
and for each fixed tuple of masks,
\[
 \text{a decoder exists}
 \quad\Longleftrightarrow\quad
 \#\{j\in[n]:C_j\ge sL_j^*\}\ge m .
\]
\end{central}
\noindent\hyperref[proof:A]{Proof in Section~\ref*{sec:conclusion}.}

\begin{central}[Pairing channels]\label{thm:B}
In the setting of Theorem~\ref{thm:A}, let \(n\ge m\) and suppose
the prices satisfy \(\rho_jP_j=\kappa\) for the same \(\kappa>0\)
in all channels. Put \(\lambda=(2m-n)_+\). Require \(k=m\) when
\(\lambda>0\). Select the \(\lambda\) channels with the smallest
\(u_j\) as singletons. Suppose that one can select \(m-\lambda\)
disjoint pairs from the remaining channels, each pair \(\{i,j\}\)
satisfying \(u_i+u_j<p\). Require every selected channel, including
each singleton, to be eligible. Then
\begin{equation}\label{eq:pair}
 \min_D d_\rho(D)=s\left(B_\rho+
 \kappa\left(k+\sum_{j=1}^{\lambda}u_{(j)}\right)\right).
\end{equation}
\end{central}
\noindent\hyperref[proof:B]{Proof in Section~\ref*{sec:conclusion}.}

\begin{central}[The tight case]\label{thm:C}
In the setting of Theorem~\ref{thm:A}, assume \(n=m\) and all channels
eligible. For arbitrary positive prices and in every characteristic,
\begin{equation}\label{eq:tight}
 \min_D d_\rho(D)=s\left(B_\rho+
                   \sum_{j=m-k+1}^{m}w_{(j)}\right).
\end{equation}
\end{central}
\noindent\hyperref[proof:C]{Proof in Section~\ref*{sec:conclusion}.}

\begin{central}[The cost of a pair]\label{thm:D}
In the setting of Theorem~\ref{thm:A} suppose \(n=2\), \(a=b=0\),
\(r_1=r_2=s-1\), \(u_1,u_2<p\), and both channels are eligible.
Set \(P=p^{s-1}\). With unit prices,
\begin{equation}\label{eq:paircost}
 \min_D d_1(D)=s\left(A_1+A_2+
 P\big(1+(u_1+u_2-p+1)_+\big)\right).
\end{equation}
\end{central}
\noindent\hyperref[proof:D]{Proof in Section~\ref*{sec:conclusion}.}

For the common last slot and unit prices, one has \(\kappa=p^{s-1}\).
If \(p>\max(2\max_j u_j,m-1)\) and all channels are eligible,
every choice of pairs works and \(k=m\). In particular, a common
aperture gives the formula in the abstract. Theorem~\ref{thm:B}
also allows \(\lambda=0\) with \(k<m\), and it permits unequal
slot weights when prices compensate for them. For \(u_j=0\) in every
channel the assertions agree on their common domains with
\cite[Theorem~2]{jets}, which treats more general prices and channel
configurations below the distinguishing slots.

\subsection{Translation after a power}
A second question asks how much divisibility can be lost when
a centred power is translated. The data in this paragraph are
independent of the channel model. Take a field of characteristic $p$,
length $s\ge1$ and an integer $e\ge1$ prime to $p$.
For independent Witt vectors $G,V,\Delta$ and a polynomial $F$
in the slots of one vector with extra indeterminates $Y$, write
$b_e(F)=\ord_{G_0}F(G^e,Y)$, where the order counts divisibility
by $G_0$, with order $+\infty$ for zero. A vector $c\in\mathbb R^s$
is admissible if for every such polynomial and every multi-index
$\alpha\in\mathbb Z_{\ge0}^s$,
\[
 \ord_{G_0}[\Delta^\alpha]F(G^eV+\Delta,Y)
 \ge b_e(F)-\sum_{j=0}^{s-1}c_jp^j\alpha_j .
\]
Here the brackets extract the indicated monomial coefficient.
\begin{central}[Slot losses]\label{main:slot-loss}
For $s,e\ge2$ the vector $c_j=e+s-2-j$ is admissible and is the
coordinatewise minimum if $p>e+s-3$. For $e=1$ or $s=1$ the minimum
is $(e,0,\ldots,0)$. For all primes the region is cut out by
finitely many explicit rational inequalities. At $(p,e,s)=(2,3,3)$
the minimum is $(4,5/2,2)$.
\end{central}
The criterion in Section~\ref{sec:anisotropic-witt} uses no
decodability hypothesis. It applies to one moving vector.

Section~\ref{sec:strategy} describes the proof. Sections~\ref{sec:translation}--%
\ref{sec:lower} develop the two interpolation constructions and the
coefficient obstructions. Section~\ref{sec:conclusion} proves the
formulas. Section~\ref{sec:scope} treats examples, including failures
outside the hypotheses. Section~\ref{sec:many} gives a separate
many-label criterion and its sharp combinatorial weight budget for
a fixed multiplier, extending the uniform count in
\cite[\S50.3, Lemma~50.2, pp.~191--194]{pm}.
Sections~\ref{sec:limits}--\ref{sec:code} discuss the arithmetic
limitations and exact finite checks.

\section{Proof strategy and dependencies}\label{sec:strategy}
The translated tests stay inside their Carnot bounds even though
their small weights can increase. For a singleton, ordinary two-point
interpolation constructs each output row. For a pair we homogenize
the prescribed rectangular jets. The two resulting algebras
decompose into cyclic modules whose lengths change with the
characteristic. Their tensor product over the homogenizing variable
detects precisely when the interpolation degree increases.
The two-variable strong Lefschetz property,
meaning maximal rank for multiplication by each power of one linear
form in each degree, is classical. See Nicklasson
\cite[\S1 and Theorem~3.2]{nick} for its classification in odd
characteristic and the history of the large-characteristic criterion. The ungraded block sizes below
are classical as well. See the statement of Renaud's formula in
Glasby, Praeger and Xia \cite[\S2, Proposition~8, p.~5 of the preprint]{gpx}.
We give explicit homogeneous generators to track the degrees
where the blocks begin.

For the converse, we use the affine separation in
\cite[Theorem~2, p.~7]{jets}. Each choice of local coefficient
functionals yields a Boolean separator. Varying their orders changes
the cost of all coefficients and the additional cost of actually
using a variable. The resulting family of inequalities detects the
savings from pairing channels.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 every node/.style={align=center,font=\small},
 box/.style={draw,rounded corners=2pt,minimum height=10mm,text width=3.87cm,inner sep=3pt},
 src/.style={box,draw=citeblue,dashed},
 resultbox/.style={box,thick,fill=gray!12}]
\node[src] (l) at (-4.8,0) {Jordan blocks\\\cite[Prop.~8]{gpx}};
\node[src] (w) at (0,0) {Witt laws and packets\\\cite[\S6]{oa}, \cite[Prop.~2]{hess}};
\node[src] (b) at (4.8,0) {Boolean separation\\\cite[Thms.~1--2]{jets}};
\node[box] (r) at (-4.8,-1.65) {Lemma~\ref{lem:rect}\\Rectangular jets};
\node[box] (t) at (0,-1.65) {Lemma~\ref{lem:action}\\Translations};
\node[box] (p) at (4.8,-1.65) {Lemma~\ref{lem:phi}\\Coefficient costs};
\node[box] (z) at (0,-3.4) {Proposition~\ref{prop:many}\\Fixed multiplier};
\node[box] (u) at (-4.8,-3.4) {Lemma~\ref{lem:block}\\Block rows};
\node[box] (v) at (4.8,-3.4) {Lemma~\ref{lem:sep}\\Separating polynomial};
\node[box] (a) at (-4.8,-5.15) {Lemma~\ref{lem:combine}\\Decoder};
\node[box] (h) at (4.8,-5.15) {Lemma~\ref{lem:boolean}\\Boolean degree};
\node[box] (g) at (0,-6.7) {Matching the bounds\\Section~\ref{sec:conclusion}};
\node[resultbox] (i) at (-4.8,-8.45) {Theorem~\ref{thm:A}\\Feasibility};
\node[resultbox] (j) at (0,-8.45) {Theorem~\ref{thm:B}\\Pairing};
\node[resultbox] (k) at (4.8,-8.45) {Theorem~\ref{thm:C}\\Tight case};
\node[resultbox] (d) at (0,-5.15) {Theorem~\ref{thm:D}\\Exact pair cost};
\draw[->] (a)--(d);
\draw[->] (v.south west)--(d.north east);
\foreach \i/\j in {w/t,l/r,b/p,r/u,t/z,t/p,u/a,p/v,v/h,a/g,h/g,g/i,g/j,g/k}
 \draw[->] (\i)--(\j);
\draw[->] (t.south west) -- (u.north east);
\end{tikzpicture}

\small Arrows point from inputs to their uses. Dashed boxes give
sources of methods rederived here. Plain boxes give the steps, and
shaded boxes give the main results. The fixed-multiplier branch
also uses the criterion of \cite[Proposition~4]{jets} and the
count in \cite[Lemma~50.2]{pm}, both proved below in the required form.
Theorem~\ref{thm:D} also uses the sharp lower bound in
Lemma~\ref{lem:rect}, the path in Lemma~\ref{lem:phi} and affine
separation from Lemma~\ref{lem:sep}.
The threshold calculation in Lemma~\ref{lem:combine} is reused in
Lemma~\ref{lem:boolean}.
\end{center}

\noindent The independent power calculation follows a second diagram.
\begin{center}
\begin{tikzpicture}[>=Stealth,
 b/.style={draw,rounded corners=2pt,align=center,font=\small,
 text width=39mm,minimum height=10mm}]
\node[b,dashed,draw=citeblue] (w) at (0,0) {Translation method\\\cite[Lemma~3.3]{oa}};
\node[b] (c) at (4.9,0) {Exact region\\Prop.~\ref{prop:anisotropic-criterion}};
\node[b] (l) at (9.8,0) {Slot minimum\\Theorem~\ref{thm:anisotropic-jet}};
\node[b] (f) at (4.9,-1.7) {Digit reduction\\Prop.~\ref{prop:finite-loss}};
\node[b,fill=black!5] (t) at (9.8,-1.7) {Theorem~\ref{main:slot-loss}\\Example~\ref{ex:smallp}};
\foreach \i/\j in {w/c,c/l,c/f,l/t,f/t} \draw[->] (\i)--(\j);
\end{tikzpicture}
\end{center}
\section{Translation and interpolation}\label{sec:translation}

\begin{lemma}[Normal coordinates]\label{lem:action}
The factor \(N\) exists uniquely and
\(N(gN(g'))=N(gg')\). For fixed \(g\) the substitution
\(L\mapsto N(gL)\) preserves the Carnot filtration in both directions.
Here the filtration consists of the spaces of polynomials of
Carnot weight at most each nonnegative integer.
For \(g=\iota(y)\) it adds \(y\) to the central entry by Witt addition
and leaves every other entry unchanged.
\end{lemma}
\begin{proof}
\emph{Integral operations.}
Specialize the ghost-coordinate argument of
\cite[Lemma~1 and Proposition~2]{hess} to powers of \(p\).
In a polynomial ring over \(\Z\) let \(\sigma\) fix the integers
and send each indeterminate to its \(p\)-th power.
Then \(\sigma(f)\equiv f^p\bmod p\) for every polynomial \(f\).
The binomial expansion shows that if \(f\equiv g\bmod p^t\),
\(t\ge1\), then \(f^p\equiv g^p\bmod p^{t+1}\). Indeed the
linear term gains a factor \(p\) and each higher term contains
\(p^{2t}\). Applying this repeatedly gives
\[
 f^{p^{r-\nu}}\equiv
 \sigma(f)^{p^{r-\nu-1}}\pmod{p^{r-\nu}}
 \qquad(0\le\nu<r).
\]
Consequently a ghost list \(b_r=\mathsf w_r(X)\)
satisfies \(b_r\equiv\sigma(b_{r-1})\bmod p^r\) for \(r\ge1\).
Conversely, from such a list put \(X_0=b_0\), and, having solved
the earlier equations, take
\[
 X_r=p^{-r}\Big(b_r-\sum_{\nu<r}p^\nu X_\nu^{p^{r-\nu}}\Big).
\]
The preceding congruences make the numerator divisible by \(p^r\).
This gives unique integral polynomial coordinates. The list
condition is preserved by sums, negatives and products, so it
constructs all three laws. The unit has slots \((1,0,\ldots,0)\).
The ring identities hold by injectivity of the triangular ghost map
over these polynomial rings. Specializing them gives the
laws over any coefficient algebra.

\emph{Zero slots and factorization.}
Witt vectors with disjoint occupied slots add coordinatewise,
because the ghost polynomials of their coordinatewise union give
the sum over \(\Z\). Zero initial slots are preserved under
addition and negation by truncation. For a product assume that the
first \(e_1,e_2\) slots of the two inputs respectively are zero.
Over the universal polynomial ring each ghost component of the
product is divisible by \(p^{e_1+e_2}\). Inductively the product
coordinates \(X_r\) are divisible by \(p\) for \(r<e_1+e_2\).
Indeed the terms with \(\nu<r\) in the recursion are divisible by
\(p^{\nu+p^{r-\nu}}\), hence by \(p^{r+1}\), and the same holds
for \(b_r\). Reduction modulo \(p\) proves the initial
vanishing of the product.

We now give the normal form calculation of
\cite[\S6.1, Lemma~6.1]{oa} and \cite[p.~4]{jets}.
The preceding zero-slot rules, matrix multiplication and
the finite geometric expansion for a unitriangular inverse now show
that \(H\) is a subgroup. To solve \(g=Lh\), work in order of
increasing step \(e\). In position \((i,i+e)\) subtract
\(\sum_{i<j<i+e}L_{ij}h_{j,i+e}\) from \(g_{i,i+e}\).
All factors in this sum were determined at smaller steps.
Split the result into the slots below \(e\) and the remaining slots.
Their disjoint addition recovers that result and forces both entries.
This proves existence and uniqueness. Right multiplication by \(H\)
leaves the low factor unchanged, proving the composition law.

\emph{Filtered substitution.} For addition and negation, slot \(r\) is homogeneous of small
weight \(p^r\). For multiplication it is bihomogeneous of weight
\(p^r\) in each input. Indeed in the ghost recursion the earlier
slots are raised to \(p^{r-\nu}\), so induction gives precisely
these degrees before dividing by \(p^r\) over the integers.
Reduction modulo \(p\) preserves the upper bounds. In a matrix
product the steps of two multiplied entries sum to the
output step. A monomial in the slot-\(r\) product of entries of
steps \(e_1,e_2\) has Carnot weight \(e_1p^r+e_2p^r\). Thus
the product and the recursive subtraction for \(N\) both preserve
homogeneity in each output slot. Splitting a slot either retains
it or sets it to zero. Specializing one to constants can only decrease
the weights. The inverse substitution uses \(g^{-1}\) by the
composition law. Finally, a central translation of a low matrix
is already low, since the central step is \(s\).
\end{proof}

\begin{lemma}[Exact interpolation for two rectangles]\label{lem:rect}
Let \(0\le U_0,V_0<p\) be integers, and let \(H_0=U_0+V_0\).
The smallest total degree bound permitting arbitrary prescribed classes
in the two quotients of \(\kk[x,y]\) by
\[
 (x^{U_0+1},y^{V_0+1}),\qquad
 ((x-1)^{U_0+1},(y-1)^{V_0+1})
\]
is
\[
 D_0=\max\{H_0+1,\ 2H_0-p+2\}.
\]
At this bound one can also impose degrees in \(x,y\) at most
\(2U_0+1,2V_0+1\), respectively.
\end{lemma}
\begin{proof}
\emph{Homogenization.}
Give \(S=\kk[x,y,z]\) the standard grading and put
\(I=(x^{U_0+1},y^{V_0+1})\) and
\(J=((x-z)^{U_0+1},(y-z)^{V_0+1})\).
For any \(d'\ge H_0\) each affine class has a homogeneous representative
of degree \(d'\), obtained by homogenizing its translated monomial
expansion. The kernels of dehomogenization to the two affine quotients
on \(S_{d'}\) are \(I_{d'}\) and \(J_{d'}\). Indeed, in coordinates
\(x,y,z\) for the first quotient, and \(x-z,y-z,z\) for the second,
the surviving degree-\(d'\) monomials map bijectively to the corresponding
affine monomial bases. Two lifts \(f,g\) admit a common lift precisely
when \(f-g\in(I+J)_{d'}\). If \(f-g=i+j\) with \(i\in I_{d'}\)
and \(j\in J_{d'}\), take \(f-i=g+j\). Conversely subtract the
two congruences of any common lift. Thus arbitrary interpolation
is possible exactly when \((S/(I+J))_{d'}=0\).

\emph{A cyclic decomposition.}
For \(0\le q_0<p\) let
\[
 T_{q_0}=\kk[\alpha,\beta]/(\alpha^{q_0+1},\beta^{q_0+1}),
 \qquad z=\alpha+\beta,\qquad f_{q_0}=\max(0,2q_0-p+2).
\]
To compare the ungraded sizes with \cite[Proposition~8]{gpx},
the tensor product of two unipotent blocks of size \(q_0+1\)
acts here by \((1+\alpha)(1+\beta)\). Indeed multiplication
by \(1+\alpha\) on the powers of \(\alpha\) is one such block,
and likewise for \(\beta\). Subtracting the identity leaves
\(\alpha+\beta+\alpha\beta\). The algebra automorphism fixing
\(\alpha\) and taking \(\beta\) to \((1+\alpha)\beta\) sends
\(z\) to this element. It is invertible since \(\alpha\)
is nilpotent. We now prove the needed graded statement directly.

As a graded \(\kk[z]\)-module, \(T_{q_0}\) is the direct sum of one cyclic
summand starting in each degree \(0\le i\le q_0\). We show that its
length, meaning the number of nonzero homogeneous pieces, is
\[
 L_{q_0,i}=
 \begin{cases}
 p & i<f_{q_0},\\
 2q_0-2i+1 & i\ge f_{q_0}.
 \end{cases}
\]
Since \(z^p=\alpha^p+\beta^p=0\), for \(i<f_{q_0}\) take
\(\gamma_i=\alpha^i\), killed by \(z^p\). For \(i\ge f_{q_0}\) put
\[
 \gamma_i=\sum_{r=0}^i(-1)^r
 \binom{q_0-i+r}{r}\binom{q_0-r}{i-r}\alpha^r\beta^{i-r}.
\]
The classes of these elements form a basis of
\(T_{q_0}/(z)=\kk[\alpha]/(\alpha^{q_0+1})\).
Indeed at \(\beta=-\alpha\) the latter expression gives
\[
 (-1)^i\alpha^i\sum_{r=0}^i
 \binom{q_0-i+r}{r}\binom{q_0-i+(i-r)}{i-r}
 =(-1)^i\alpha^i\binom{2q_0-i+1}{i}.
\]
The convolution is the degree-\(i\) coefficient of
\((1-X)^{-2(q_0-i+1)}\), obtained by multiplying two copies
of \((1-X)^{-(q_0-i+1)}\) over the integers. The binomial coefficient
is nonzero in \(\kk\), since \(2q_0-i+1<p\).

Define a degree \(-1\) linear operator \(E\) on the monomial basis by
\begin{align*}
 E(\alpha^e\beta^q)
 &=e(q_0+1-e)\alpha^{e-1}\beta^q\\
 &\quad+q(q_0+1-q)\alpha^e\beta^{q-1},
\end{align*}
omitting zero terms. For \(i\ge f_{q_0}\) we have \(E\gamma_i=0\).
Writing \(c_r\) for the coefficients in the displayed formula for
\(\gamma_i\), for \(0\le r<i\) one has
\[
 \frac{c_{r+1}}{c_r}
 =-\frac{q_0-i+r+1}{r+1}\frac{i-r}{q_0-r}.
\]
All factorials here involve integers at most \(q_0<p\).
Hence the contributions to \(\alpha^r\beta^{i-1-r}\) cancel by
\[
 (r+1)(q_0-r)c_{r+1}=-(i-r)(q_0+1-i+r)c_r\quad(0\le r<i).
\]
On degree \(d'\), \(Ez-zE\) acts by \(2q_0-2d'\). The differences
of consecutive coefficients are \(q_0-2e\) and \(q_0-2q\), including
the endpoints where a power vanishes. Consequently induction gives
\[
 E z^h \gamma_i=h(2q_0-2i-h+1) z^{h-1}\gamma_i\qquad(h\ge1).
\]
Indeed the next coefficient is obtained by adding \(2q_0-2i-2h\).
In every degree \(d'>q_0\) the operator \(E\) is injective.
For a nonzero element choose its smallest \(\alpha\)-exponent \(e\).
Then \(1\le e\le q_0\), and the term with exponent \(e-1\) in
the image has nonzero multiplier \(e(q_0+1-e)\) and cannot cancel.
For \(i\ge f_{q_0}\), at \(h=2q_0-2i+1\) the displayed coefficient vanishes, in degree
\(2q_0-i+1>q_0\). Thus \(z^{2q_0-2i+1}\gamma_i=0\).

The \(\gamma_i\) generate the entire module since they span modulo \(z\)
and each successive remainder acquires another factor of \(z\),
which vanishes after \(p\) steps. The strings \(\gamma_i,z\gamma_i,\ldots,z^{L_{q_0,i}-1}\gamma_i\)
therefore span
and have total size
\[
 p f_{q_0}+\sum_{i=f_{q_0}}^{q_0}(2q_0-2i+1)
 =p f_{q_0}+(q_0+1-f_{q_0})^2=(q_0+1)^2.
\]
For the last equality use \(f_{q_0}=0\) or \(p=2q_0+2-f_{q_0}\).
This equals the dimension of \(T_{q_0}\), proving the decomposition.

\emph{Joining the factors.}
Taking \((\alpha,\beta)=(x,z-x)\) in one factor and
\((y,z-y)\) in the other gives
\[
 S/(I+J)=T_{U_0}\otimes_{\kk[z]}T_{V_0}.
\]
Both presentations use the same \(z\), with relations in \(x\)
and \(y\) separately. The tensor product of strings beginning in
degrees \(i,j\) has top degree
\[
 i+j+\min(L_{U_0,i},L_{V_0,j})-1,
\]
because
\[
 \kk[z]/(z^{h_1})\otimes_{\kk[z]}\kk[z]/(z^{h_2})
 \simeq\kk[z]/(z^{\min(h_1,h_2)}).
\]
Indeed a tensor of the two generators generates, is annihilated by
both powers and maps to \(1\) under multiplication modulo the smaller
power. Thus no earlier power annihilates it.
If \(i\ge f_{U_0}\) and \(j\ge f_{V_0}\), this degree is at most
\(H_0\), by bounding the minimum by the average. If \(i<f_{U_0}\),
the first string has length \(p\), at least the length of the second.
The top degree is then at most
\[
 i+2V_0\le 2U_0-p+1+2V_0=2H_0-p+1.
\]
The case \(j<f_{V_0}\) is symmetric. The tensor with
\(i=U_0,j=V_0\) is nonzero in degree \(H_0\).
If \(H_0\ge p\), assume \(U_0\ge V_0\) by symmetry.
Then \(f_{U_0}>0\). Take \(i=f_{U_0}-1\) and choose a string in
\(T_{V_0}\) reaching degree \(2V_0\), which exists because
\(\alpha^{V_0}\beta^{V_0}\ne0\).
The tensor reaches \(i+2V_0=2H_0-p+1\).
Since \(f_{U_0}\le U_0+1\) the chosen first index belongs
to the stated range. The top degree of the quotient is therefore \(D_0-1\).
The homogenization criterion proves sufficiency in degree \(D_0\)
and failure for some data in degree \(D_0-1\).
Finally divide the affine lift by the monic polynomials
\(x^{U_0+1}(x-1)^{U_0+1}\) and \(y^{V_0+1}(y-1)^{V_0+1}\),
retaining the remainders. Both divisors belong to both affine
ideals and each reduction decreases its own degree without
increasing any other degree.
\end{proof}

\section{Construction of decoding rows}\label{sec:upper}
In channel \(j\) pull a polynomial \(f\) back to
\[
 \mathcal T_j f(L)=f(N(g_{0j}L)).
\]
By Lemma~\ref{lem:action} this is a linear automorphism of
\(\mathcal P_j\) with inverse using \(g_{0j}^{-1}\). Each monomial
is sent to a sum with no greater Carnot cost in that channel, so
all positive price bounds are preserved in both directions. A
functional \(v\) becomes \(v\circ\mathcal T_j^{-1}\), which has the
same value on \(\mathcal T_j f\) as \(v\) had on \(f\). In particular
arbitrary factors remain arbitrary. On a packet generator the
composition law gives
\[
 [\delta^I](\mathcal T_j^{-1} f)(N(g_{ij}\delta))
   =[\delta^I] f\big(N(g_{0j}^{-1}g_{ij}\delta)\big).
\]
Thus in the new coordinates the label \(i\)
evaluates at \(L=\iota(i\Delta_j)\delta\), where
\(\Delta_j=y_{1j}-y_{0j}\) and the notation \(i\Delta_j\) means
either \(0\) or \(\Delta_j\). Let \(\xi_j\ne0\) be slot \(r_j\)
of \(\Delta_j\), and \(x_j\) be central slot \(r_j\) of \(L\)
divided by \(\xi_j\). Thus at label \(i\),
\(x_j=i+\delta_{\mathrm{cen},r_j}/\xi_j\). Central lower slots
and all noncentral slots have their increment values. Indeed,
truncating the Witt sum through slot \(r_j\), the summand
\(i\Delta_j\) vanishes in all lower slots, so addition in this
last retained slot is ordinary addition.
The pulled test \(\widetilde M_j=\mathcal T_jM_j\) has Carnot weight
at most \(sA_j\), though it may leave the span of \(\BB_j\).
A higher central slot would cost at least \(spP_j\) when present.
As \(A_j<L_j^*\), condition \eqref{eq:slot} excludes it.

\begin{lemma}[One or two channels]\label{lem:block}
Take a block \(G\) consisting of one eligible channel or of two
eligible channels with \(u_j<p\) for each \(j\in G\).
Put \(M_G=\prod_{j\in G}\widetilde M_j\).
There exist \(F_G^0,F_G^1\) summing to \(M_G\) as polynomials,
with individual costs \(\ca_j\le sL_j^*\).
When all factors of \(G\) lie in the packet for label \(i\),
\(F_G^i\) pairs as \(M_G\) and \(F_G^{1-i}\) pairs as zero.
For a pair with \(\rho_jP_j=\kappa\) on \(G\), each has
price-weighted cost at most
\[
 s\left(\sum_{j\in G}\rho_jA_j+
    \kappa\left(1+\left(\sum_{j\in G}u_j-p+1\right)_+\right)\right).
\]
\end{lemma}
\begin{proof}
It suffices to interpolate \(F_G^1\) with residues zero at label
zero and \(M_G\) at label one, and take \(F_G^0=M_G-F_G^1\).
Work term by term. In each channel write the term as
\(K_j x_j^{h_j}\), ignoring its scalar coefficient, where \(K_j\)
is a monomial in unchanged variables of small weight \(w_j'\).
Thus its Carnot weight is at most \(sw_j'\).
If \(w_j'>A_j\) for some \(j\in G\), use zero in \(F_G^1\)
for this term. Indeed \(K_j\) is unchanged in the increments,
so the term vanishes against both packet restrictions regardless
of the power of \(x_j\).
Keep the original term in the polynomial \(M_G\).
Otherwise put
\[
 U_j=\left\lfloor (A_j-w_j')/P_j\right\rfloor,\qquad
 0\le U_j\le u_j.
\]
The required restrictions after factoring out the unchanged
monomials are the residues modulo the ideal generated by
\((x_j-i)^{U_j+1}\), \(j\in G\). Indeed a higher increment power
would have small weight exceeding \(A_j\) after multiplication
by \(K_j\). This argument allows \(h_j>U_j\).

For a singleton, \(x_j^{U_j+1}\) and \((x_j-1)^{U_j+1}\)
have no common root. Their greatest common divisor is one. Thus
a multiple of the first is congruent to one modulo the second,
by the Euclidean algorithm. Multiplying by \(x_j^{h_j}\) and
reducing modulo their product gives the required representative
of degree at most \(2U_j+1\). Its uniqueness follows since a
difference satisfying both zero conditions is divisible by the
product. For a pair apply Lemma~\ref{lem:rect}.
Multiply by the unchanged monomials and restore the coefficient.
In each channel the cost divided by \(s\) is bounded by
\[
 w_j'+(2U_j+1)P_j
 =(w_j'+U_jP_j)+(U_j+1)P_j\le A_j+(u_j+1)P_j.
\]
For the pair put \(h_G=\sum_{j\in G}U_j\) and
\(q_G=\sum_{j\in G}u_j\). By Lemma~\ref{lem:rect} its
interpolant in the two normalized variables has total degree at
most \(h_G+1+(h_G-p+1)_+\). The cost divided by \(s\) is at most
\begin{align*}
 &\sum_{j\in G}\rho_jw_j'+\kappa(h_G+1+(h_G-p+1)_+)\\
 &=\sum_{j\in G}\rho_j(w_j'+P_jU_j)+\kappa(1+(h_G-p+1)_+)\\
 &\le \sum_{j\in G}\rho_j A_j+\kappa(1+(q_G-p+1)_+).
\end{align*}
The polynomial \(M_G\) itself respects these bounds, so subtraction
preserves them. Summing proves the assertion.
\end{proof}

\begin{lemma}[Combining blocks]\label{lem:combine}
Given \(m\) disjoint blocks as in Lemma~\ref{lem:block}, a decoder
exists. Suppose \(\rho_iP_i=\rho_jP_j\) within each pair.
Assign to a singleton \(\{j\}\) the cost \(w_j\) and to a pair
\(\{i,j\}\) the cost \(\rho_iP_i(1+(u_i+u_j-p+1)_+)\). For these \(m\) costs
\(c_1',\ldots,c_m'\) the construction satisfies
\[
 d_\rho(D)\le s\left(B_\rho+\sum_{j=m-k+1}^m c'_{(j)}\right).
\]
In particular, if \(n=m\), singleton blocks give the upper
bound in \eqref{eq:tight}.
\end{lemma}
\begin{proof}
Choose \(B_i\in\EE_i\). Number the blocks \(G_1,\ldots,G_m\)
and let \(J'\) be the unused channels. For \(\epsilon\in\{0,1\}^m\)
put \(\tau(\epsilon)=1\) when the number of ones is at least \(a+1\),
and zero otherwise. This comparison is performed in the integers. Form the row in the new coordinates
\begin{equation}\label{eq:row}
 \left(\prod_{j\in J'}\widetilde M_j\right)
 \sum_{\epsilon\in\{0,1\}^m}
 B_{\tau(\epsilon)}\prod_{\ell=1}^m F_{G_\ell}^{\epsilon_\ell}.
\end{equation}
At label zero at most \(a\) blocks meet an arbitrary position.
Every other block forces \(\epsilon_\ell=0\) in a nonvanishing
pairing. Thus \(\tau=0\) on all surviving terms. At label one at
least \(m-b=a+1\) blocks force \(\epsilon_\ell=1\), so \(\tau=1\).
In either case factor out \(B_i\) and sum over the unrestricted
block choices. The identity \(F_G^0+F_G^1=M_G\) recovers the
full test even in blocks containing arbitrary factors.
This proves \eqref{eq:diff} and \eqref{eq:recover} first on simple
tensors and then on their span after undoing the substitution.
A positive price vector meeting the within-pair equalities always
exists, for instance \(\rho_j=P_j^{-1}\).

For the sharper cost assertion define
\(M_{\mathrm{all}}=\prod_j\widetilde M_j\). Write
\(B_{\tau}=B_0+\tau(B_1-B_0)\) in \eqref{eq:row}. The constant
part contributes \(B_0 M_{\mathrm{all}}\). Expand
\(F^0_{G_\ell}=M_{G_\ell}-F^1_{G_\ell}\) in the rest. After
removing the unused factors and \(B_1-B_0\), the products are
\[
 \prod_{\ell\in S} F^1_{G_\ell}
 \prod_{\ell\notin S}M_{G_\ell},
 \qquad S\subseteq [m].
\]
To contribute to the product indexed by \(S\), the positions of
the ones of \(\epsilon\) must be a subset of \(S\) of size at least
\(a+1\). Each further index in \(S\) supplies a minus sign.
For \(l=|S|\ge a+1\) the coefficient is
\begin{equation}\label{eq:binom}
 \sum_{h=a+1}^{l}(-1)^{l-h}\binom{l}{h}
 =(-1)^{l-a-1}\binom{l-1}{a}.
\end{equation}
Indeed replacing \(\binom lh\) by
\(\binom{l-1}{h}+\binom{l-1}{h-1}\) gives two alternating sums
over \(a+1,\ldots,l-1\) and \(a,\ldots,l-1\) with opposite signs
on the common range. The term at \(a\) remains. Smaller sets have coefficient
zero. This is the threshold expansion of \cite[p.~2]{jets}.
Thus every surviving product uses at most \(k\) interpolants.
The other blocks and unused factors contribute only their test
bounds. By Lemma~\ref{lem:block} each interpolated block contributes
at most \(s c_\ell'\) beyond its test bound. Since the blocks are
disjoint, adding the \(k\) largest increments bounds the cost.
\end{proof}

\section{A family of coefficient obstructions}\label{sec:lower}
For each channel select an integer \(v_j\) satisfying
\begin{equation}\label{eq:v}
 0\le v_j\le u_j,\qquad
 \binom{u_j}{u_j-v_j}\ne0\quad\text{in }\kk .
\end{equation}
Both endpoints are always available. The next lemma trades a fixed
degree cost against the cost of distinguishing a channel.

\begin{lemma}[Two functionals per channel]\label{lem:phi}
In each channel \(j\), there exists a test in
\(\operatorname{span}_{\kk}\BB_j\) for which the following holds for every choice
\eqref{eq:v}. In the new coordinates there are functionals
\(\phi_{0j},\phi_{1j}\) belonging to the respective packets,
both taking value one on the pulled test. For each monomial \(\nu\in\Omega_j\),
\begin{align}
 \phi_{0j}(\nu)\ne0&\ \Longrightarrow\
 \ca_j(\nu)\ge s(A_j-v_jP_j),\label{eq:base}\\
 (\phi_{1j}-\phi_{0j})(\nu)\ne0&\ \Longrightarrow\
 \ca_j(\nu)\ge s(A_j+(v_j+1)P_j).\label{eq:extra}
\end{align}
\end{lemma}
\begin{proof}
Suppress the channel index. Write \(Z_\nu\) for the central slots
in the original coordinates and \(\alpha_\nu\) for those of
\(N(g_0)\). With \(\xi\) denoting the first nonzero slot of \(\Delta\)
at index \(r\), take the test
\[
 M=(Z_0-\alpha_0)^R
    \left(\frac{Z_r-\alpha_r}{\xi}\right)^u .
\]
It is in the required span by \(R+uP=A\). When \(r=0\), \(R=0\)
and the first factor is omitted.

Write \(\mathsf t(T)=(T,0,\ldots,0)\), and let \(V_W\) shift the
slots one place to the right, inserting a zero and discarding the
last slot. In the new coordinates restrict \(L\) to a pure central element
with central Witt vector
\begin{equation}\label{eq:path}
 i\Delta+\mathsf t(T)+V_W^r\mathsf t(\xi(x-i))
\end{equation}
at label \(i\), taking \(T=0\) and omitting its extraction for
\(R=0\). When present, the two increments have disjoint slot sets, since
\(R>0\) implies \(r>0\). For \(0\le e\le u\), extracting
\([T^R(x-i)^e]\) costs \(R+eP\le A\) in the increment, with
scalar factor \(\xi^e\) from slot \(r\). This is an allowed
packet functional. When \(R=0\) we interpret \([T^R]\) as the
identity after specialization at zero. The centre \(N(g_0)\)
adds by Witt addition when the original coordinates are restored,
by centrality and Lemma~\ref{lem:action}. If \(R>0\), the base
factor becomes \(T^R\). At \(T=0\) all added slots below \(r\)
are zero and the addition at \(r\) increments that slot by \(\xi x\).
Therefore \([T^R]\widetilde M=x^u\) in either restriction.

We next construct functionals on ordinary one-variable jets.
For \(f\in\kk[x]\), let \(Q_0(f)\) be the polynomial of degree
\(\le2v+1\) equal to \(f\) modulo \(x^{v+1}\) and zero modulo
\((x-1)^{v+1}\). Let \(Q_1(f)\) interpolate zero and \(f\)
in the same order. Both exist uniquely by the Chinese remainder
theorem. Set
\[
 \ell_0(f)=[x^{2v+1}]Q_0(f),\qquad
 \ell_1(f)=-[x^{2v+1}]Q_1(f).
\]
For \(\deg f\le2v\) the two functionals agree, since
\(Q_0(f)+Q_1(f)=f\). Also
\(Q_0(x^v)=(-1)^{v+1}x^v(x-1)^{v+1}\), so
\(\ell_i(x^v)=(-1)^{v+1}\).

Put \(h=u-v\), and define the Hasse derivative
\(\partial^{[h]}f(x)=[z^h]f(x+z)\).
In particular \(\partial^{[h]}x^u=\binom uh x^v\). Apply
\[
 \phi_i=
 \frac{\ell_i\circ\partial^{[h]}\circ[T^R]}
      {(-1)^{v+1}\binom uh}
\]
after substitution \eqref{eq:path}. The denominator is nonzero
by \eqref{eq:v}. An order \(\le v\) jet after differentiation
uses orders at most \(h+v=u\) at the same point, by expanding
\((x-i)^e\) under \(x\mapsto x+z\). Hence \(\phi_i\) belongs
to its packet and takes value one on the chosen test.

A monomial involving a central slot above \(r\) already costs
at least \(spP\), which suffices for both claimed bounds by
\eqref{eq:slot}. For the remaining monomials the two substitutions coincide. In fact, first add
\(i\Delta\) and \(V_W^r\mathsf t(\xi(x-i))\). The lower slots vanish and
slot \(r\) is \(i\xi+\xi(x-i)=\xi x\) at either label.
Possible carries in higher slots have already been accounted for.
When \(T\) is present, its slot is disjoint from the entire sum
and adds without carry. The noncentral variables specialize to zero.
A monomial surviving \([T^R]\)
with \(x\)-degree \(e\) costs at least \(s(R+eP)\). For
\(\phi_0\ne0\) one needs \(e\ge h\). For a difference one needs
\(e-h\ge2v+1\) since the two \(\ell_i\) agree through degree \(2v\).
The costs are therefore bounded below by
\[
 s(R+hP)=s(A-vP),\qquad
 s(R+(h+2v+1)P)=s(A+(v+1)P),
\]
which proves \eqref{eq:base} and \eqref{eq:extra}.
\end{proof}

\begin{lemma}[Separation with variable costs]\label{lem:sep}
For any decoder and any choices \eqref{eq:v}, there is a multilinear
polynomial \(F(\epsilon_1,\ldots,\epsilon_n)\) equal to zero on
Boolean vectors of weight \(\le a\) and one on vectors with at most
\(b\) zeros. For every nonempty \(S\subseteq[n]\) with
\([\prod_{j\in S}\epsilon_j]F\ne0\),
\begin{align}
 C_j&\ge s(A_j+(v_j+1)P_j) &&(j\in S),\label{eq:cap}\\
 d_\rho(D)&\ge s\left(
 \sum_{j=1}^n\rho_j(A_j-v_jP_j)
 +\sum_{j\in S}\rho_j(2v_j+1)P_j\right).\label{eq:dual}
\end{align}
\end{lemma}
\begin{proof}
Use the output row for the product of the tests in
Lemma~\ref{lem:phi}. Linear combinations of rows preserve upper
cost bounds. In the new coordinates apply, entrywise,
\[
 \bigotimes_{j=1}^n
 \left(\phi_{0j}+\epsilon_j(\phi_{1j}-\phi_{0j})\right).
\]
At a Boolean point of weight at most \(a\), the tensor is in the
label-zero subspace, since factors choosing label one can be viewed
as arbitrary. With at most \(b\) zeros it is in the label-one
subspace. Here the weight of a Boolean vector is its number of
ones. Both assertions also hold in original coordinates by dual
translation. Each tensor evaluates the chosen test to one, so the
resulting matrix belongs to the corresponding \(\EE_i\) by
\eqref{eq:diff}--\eqref{eq:recover}.

Choose \(B_i\in\EE_i\) and write \(\EE_i=B_i+\mathcal U_i\) for the direction
spaces \(\mathcal U_i\). Disjointness implies \(B_1-B_0\notin \mathcal U_0+\mathcal U_1\).
Extend a basis of \(\mathcal U_0+\mathcal U_1\) by this vector and then to a full
basis. Its coordinate functional on the added vector, applied after
subtracting \(B_0\), separates the two affine spaces. This gives
the required \(F\). For a nonconstant coefficient the affine shift
has no effect. For a row monomial \(\prod_j\nu_j\) the contribution before
applying the scalar functional is its matrix coefficient times
\[
 \prod_{j\in S}(\phi_{1j}-\phi_{0j})(\nu_j)
 \prod_{j\notin S}\phi_{0j}(\nu_j).
\]
If the scalar coefficient is nonzero, some such product is nonzero.
In channel \(j\in S\) the difference between the required lower
bounds \eqref{eq:extra} and \eqref{eq:base} is \(s(2v_j+1)P_j\).
Applying Lemma~\ref{lem:phi} and adding costs proves both bounds.
\end{proof}

\begin{lemma}[Boolean degree, after {\cite[pp.~2--3]{jets}}]\label{lem:boolean}
A separator as in Lemma~\ref{lem:sep} depends on at least \(m\)
variables. Its degree is at least \(k\) from Section~\ref{sec:main}.
If \(n=m\), every size-\(k\) support has nonzero coefficient.
\end{lemma}
\begin{proof}
If fewer than \(m\) variables occur, among them assign at most
\(a\) ones and at most \(b\) zeros. Such an assignment exists
because their count is at most \(a+b\). Complete the unused positions
first with zeros and then with ones. The two required values differ
although the polynomial is unchanged. This includes \(m>n\),
when the two requirements already overlap.

On indicators of sets of size at most \(a\) the sum of coefficients
over all subsets is zero. Induction on cardinality shows that all
those coefficients vanish. The same argument for
\(1-F(1-\epsilon)\) uses \(b\). Thus \(f(z)=F(z,\ldots,z)\)
is divisible by \(z^{a+1}\), and \(1-f(z)\) by \((1-z)^{b+1}\).
Here \(f(0)=0\) and \(f(1)=1\), so \(f\) is nonconstant.
Let \(d'=\deg f\le\deg F\). Homogenizing \(f+(1-f)=1\), expanding \(f\)
in \(z\) and \(1-f\) in \(1-z\), gives
\[
 (X+Y)^{d'}\in (X^{a+1},Y^{b+1}).
\]
Indeed \(z^j\) becomes \(X^j(X+Y)^{d'-j}\), and \((1-z)^j\)
becomes \(Y^j(X+Y)^{d'-j}\). If \(d'<k\), multiply by
\((X+Y)^{k-1-d'}\). The coefficient of \(X^a Y^{k-1-a}\)
is \(\binom{k-1}a\ne0\) while \(0\le k-1-a\le b\), a contradiction.
For \(n=m\) the prescribed balls cover the entire cube. The unique
multilinear polynomial with these values is the threshold, since
values on indicators determine coefficients by subset induction.
Its coefficients are given by \eqref{eq:binom}.
\end{proof}

\section{Proofs of the main theorems}\label{sec:conclusion}
\phantomsection\label{proof:A}
\begin{proof}[Proof of Theorem~\ref{thm:A}]
Choose \(v_j=u_j\) throughout. By \eqref{eq:cap} only eligible
channels can appear. Lemma~\ref{lem:boolean} requires at least
\(m\) of them. Conversely choose any \(m\) eligible singletons and
apply Lemmas~\ref{lem:block} and \ref{lem:combine}. Singletons
use no restriction on the characteristic. The unused channels
fit their original bounds \(sA_j\le C_j\). This proves
Theorem~\ref{thm:A}.
\end{proof}

\phantomsection\label{proof:B}
\begin{proof}[Proof of Theorem~\ref{thm:B}]
Use the selected blocks. When \(\lambda=0\), there are \(m\)
pairs, each with block cost \(\kappa\). Lemma~\ref{lem:combine}
gives excess at most \(s\kappa k\). For the lower bound choose
\(v_j=0\) for all \(j\). Lemmas~\ref{lem:sep} and \ref{lem:boolean}
supply a support \(S\) of size at least \(k\), and \eqref{eq:dual}
then gives \(d_\rho(D)/s\ge B_\rho+\kappa|S|\). This proves
\eqref{eq:pair} in this case, even if \(k<m\).

Suppose \(\lambda>0\). Now \(k=m\), and
\(n-\lambda=2(n-m)\), so all channels are used. Each pair has
cost \(\kappa\), and each singleton costs \(\kappa(1+u_j)\).
The upper bound in Lemma~\ref{lem:combine} is
\[
 s\left(B_\rho+\kappa\left((m-\lambda)+
       \sum_{j=1}^\lambda (1+u_{(j)})\right)\right),
\]
the right side of \eqref{eq:pair}.

For the converse let \(v_j=\min(u_j,u_{(\lambda)})\).
If \(n=m\), then \(\lambda=m\), hence \(v_j=u_j\), allowed in
\eqref{eq:v} for all primes. Otherwise at least one pair is
present. Every channel outside the chosen singletons lies in a
pair, so has \(u_j<p\). The singletons have the smallest \(u_j\),
so the same holds for them. All factorials in \(\binom{u_j}{v_j}\)
are units and \eqref{eq:v} holds again.
The lower bound now uses a support of size at least \(m\).
Since \(\rho_jP_j=\kappa\), the \(m\) smallest summands in
\eqref{eq:dual} give
\[
 \frac{d_\rho(D)}s\ge B_\rho+
 \kappa\left(m+2\sum_{j=1}^m v_{(j)}-\sum_{j=1}^n v_j\right).
\]
For \(j\le\lambda\), \(v_{(j)}=u_{(j)}\). All remaining
\(v_{(j)}\) equal \(u_{(\lambda)}\). Thus
\[
 2\sum_{j=1}^m v_{(j)}-\sum_{j=1}^n v_j
 =\sum_{j=1}^\lambda u_{(j)}
   +\big(2(m-\lambda)-(n-\lambda)\big)u_{(\lambda)}
 =\sum_{j=1}^\lambda u_{(j)},
\]
because \(\lambda=2m-n\). The two bounds agree, proving
Theorem~\ref{thm:B}.
\end{proof}

\phantomsection\label{proof:C}
\begin{proof}[Proof of Theorem~\ref{thm:C}]
The upper bound is Lemma~\ref{lem:combine}. Let \(S\) consist of
the \(k\) largest \(w_j\), breaking ties arbitrarily. Choose
\(v_j=u_j\) on \(S\) and zero elsewhere. Lemma~\ref{lem:boolean}
forces the coefficient with precisely support \(S\) to be nonzero.
In \eqref{eq:dual} the combined contribution on \(S\) divided by
\(s\) is
\(\rho_j(A_j-u_jP_j+(2u_j+1)P_j)=\rho_j A_j+w_j\).
Every other position contributes \(\rho_j A_j\). This gives
\eqref{eq:tight} and proves Theorem~\ref{thm:C}.
\end{proof}

\phantomsection\label{proof:D}
\begin{proof}[Proof of Theorem~\ref{thm:D}]
There is one block and \(k=m=1\), so the upper bound is
Lemma~\ref{lem:combine} with that pair. To prove necessity take a
decoder of degree \(d_1(D)\). In each channel use the test from
Lemma~\ref{lem:phi}, replacing the exponent \(u_j\) in the second
factor by any \(e_j\) with \(0\le e_j\le u_j\). Use the product
of these two tests. On the two paths \eqref{eq:path}, extract
\([T_1^{R_1}T_2^{R_2}]\) with the same omission convention.
As both differing slots are last, the paths in the new coordinates
are identical at the two labels as polynomials in \(x_1,x_2\).
The packet at label \(i\) gives the coefficients around \(x_1=x_2=i\).
The test extracts to \(M=x_1^{e_1}x_2^{e_2}\) by the computation of
Lemma~\ref{lem:phi}. Denote the extracted row matrix by \(Q\).
Every monomial \(x_1^{j_1}x_2^{j_2}\) in \(Q\) satisfies
\begin{equation}\label{eq:extracted}
 s(R_1+R_2+P(j_1+j_2))\le d_1(D),
\end{equation}
since the two variables in each path occupy separate slots of
weights \(1,P\) and all other slots are zero.

For the affine spaces \(\EE_i=B_i+\mathcal U_i\) choose the linear functional
\(\psi\) from Lemma~\ref{lem:sep} killing \(\mathcal U_0+\mathcal U_1\) with
\(\psi(B_1-B_0)=1\). For every rectangular coefficient about
label \(i\), of orders at most \(u_1,u_2\), denote the coefficient
of \(Q\) by \(Q'\) and that of \(M\) by \(m'\).
The constraints \eqref{eq:diff}--\eqref{eq:recover} imply
\(Q'-m' B_i\in \mathcal U_i\). Indeed
\(Q'(S_{i1}-S_{i\ell})=m' B_i(S_{i1}-S_{i\ell})=0\).
At the target we also have
\(Q'S_{i_*1}=m' B_{i_*}S_{i_*1}=m'I_d\). This also handles \(m'=0\).
Thus \(\psi(Q)-\psi(B_0)M\) has class zero at the first rectangle
and class \(M\) at the second.

Put \(H_0=u_1+u_2\) and \(D_0=H_0+1+(H_0-p+1)_+\).
If \(d_1(D)<s(R_1+R_2+PD_0)\), equation \eqref{eq:extracted}
bounds the degree of \(Q\) by \(D_0-1\). The same bound holds
for \(M\), since \(H_0<D_0\). The \(M\) span the second quotient since expanding each \((x_1-1)^{e_1}(x_2-1)^{e_2}\) gives a combination
of them. Hence every pair of classes with first class zero would
lift in degree at most \(D_0-1\). For arbitrary classes first
lift the initial class by its monomial representative of degree
at most \(H_0\), subtract its second class from the prescribed
one, and lift the remaining pair with zero first class.
This contradicts the minimal degree in Lemma~\ref{lem:rect}.
Substitution of \(R_1+R_2=A_1+A_2-PH_0\) in the necessary bound
gives \eqref{eq:paircost}, proving Theorem~\ref{thm:D}.
\end{proof}

\section{Examples and counterexamples}\label{sec:scope}
\begin{example}[The first boundary]\label{ex:one}
With \(s=p=2\), \(A=2\), last-slot difference, \(n=1\) and
\(a=b=0\), one has \(P=2,\ u=1,\ k=m=1\). The cutoff is
\(2(2+2\cdot2)=12\), also the exact degree, as in
\cite[p.~7]{jets}.
\end{example}

\begin{example}[A pair at positive aperture]\label{ex:two}
Let \(a=b=0,\ n=2,\ A_1=A_2=uP\) with \(u\ge1\), a common last
slot and \(p>2u\). Both cutoffs \(s(2u+1)P\) suffice. The exact
total degree is \(s(2u+1)P\) by Theorem~\ref{thm:B}. Using a single channel
to interpolate and leaving its partner untouched gives the weaker
upper bound \(s(3u+1)P\).
For \(u=1\), consider the test \(xy\) on the two normalized slots.
A row interpolating zero at zero and \(xy\) at one through the
rectangular jets is
\[
 Q(x,y)=\frac{2x^2+2y^2-x^3-y^3+x^2y+xy^2}{4}.
\]
Indeed each term is in \((x^2,y^2)\). At \((1,1)\) the constant,
the two first derivatives and the mixed first derivative are
respectively \(4/4,\ (4-3+2+1)/4,\ (4-3+1+2)/4,\ (2+2)/4\).
All four equal one, as for \(xy\).
\end{example}

\begin{example}[A carry]\label{ex:carry}
For \(p=2\), \(n=m=3,\ a=b=1\) one has \(k=2\), because
\(\binom21=0\) in characteristic two. With common last-slot weight
\(P\), aperture \(A=P\), and unit prices, Theorem~\ref{thm:C} gives
\(s(3P+4P)=7sP\). All three cutoffs must reach \(3sP\) by Theorem~\ref{thm:A}.
\end{example}

\begin{example}[A failed degree-three interpolation]\label{ex:rectangle}
Let \(p=2\), \(u_1=u_2=1\), \(A_1=A_2=P\) and \(a=b=0\) in the
two last-slot channels. Theorem~\ref{thm:D} gives \(4sP\).
In the normalized slots \(x,y\), a polynomial vanishing modulo
\((x^2,y^2)\) and of degree at most three can use only
\(x^2,y^2,x^3,x^2y,xy^2,y^3\). Translating by \((1,1)\) produces
no mixed first coefficient, since \((1+x)^2=1+x^2\) in
characteristic two. The test \(xy\) needs that coefficient to be one
in the second class. Thus the value \(3sP\) suggested by ignoring
the pair hypothesis fails.
\end{example}

\begin{example}[Why the next slot matters]\label{ex:slot}
Take \(p=s=2\), one channel with identity mask, centres
\((0,0),(1,0)\), \(A=1\) and \(a=b=0\).
Use scalar probes with target zero,
\(d=d_{\rm pr}=1,\ c=2,\ S_{01}=S_{02}=S_{11}=1,\ S_{12}=0\).
Thus the row must recover the requested test at zero and vanish
at one. Here \(P=1,\ u=1,\ L^*=3>pP=2\).
Let \(x,y\) be the two step-one slots, and \(z,w\) the central
slots, of Carnot weights \(2,4\). The tests \(1,x,y,z\) admit rows
\[
 1-z^2,\qquad x(1-z),\qquad y(1-z),\qquad z+z^2+w .
\]
Each agrees with its test through small weight one at zero. At one
the central pair becomes \((1+z,w-z)\) by the ghost recursion,
with \(x,y\) unchanged. The four rows become
\(z^2,xz,yz,z^2+w\), all zero through small weight one.
Thus cutoff four suffices. If the cutoff were at most three,
on the pure central path \(x=y=0\) only constants and \(z\)
could occur. The constant test would force its row to be identically
one on that path by its first jet at zero. This contradicts vanishing
at one. The optimal cutoff is four, whereas dropping \eqref{eq:slot}
from Theorem~\ref{thm:A} would give six.
\end{example}

\section{The many-label budget for a fixed multiplier}\label{sec:many}
Here we allow a finite set of labels and keep the same packet and
probe definitions with a nonnegative integer \(t_i\) for each
label and one designated target. Neither \eqref{eq:probes} nor
\eqref{eq:slot} is imposed. Centres may coincide. A fixed
\(d\times d_{\rm pr}\) polynomial matrix \(F\) in the central Witt vectors
has small weight at most \(h_j\) in each channel. Assume the
\(h_j\) are nonnegative integers and \(s(A_j+h_j)\le C_j\).
Write \(\theta_j(L)\) for the central entry of
\(N(\mu_j^{-1}L)\). Consider rows \(M F(\theta_1,\ldots,\theta_n)\).
For label \(i\), the residuals are the matrices
\(F(S_{i1}-S_{i\ell})\) for all \(\ell\), and also
\(FS_{i1}-I_d\) at the target. Expand each residual at
\(Y_j=y_{ij}+\delta_{j,\mathrm{cen}}\) by Witt addition.
In a monomial of this expansion mark channel \(j\) if its
increment weight exceeds \(A_j\). Set \(z_j=(h_j-A_j)_+\) and order the \(z_{(j)}\) increasingly.

\begin{proposition}[Heterogeneous jet budget]\label{prop:many}
The rows decode if and only if every nonzero coefficient of every
translated residual at label \(i\) involves more than \(t_i\)
channels of increment weight above their respective apertures.
In particular, if at each label \(i\) all residuals vanish through
total small weight
\[
 R_i^*=\sum_{j=1}^n\min(A_j,h_j)+
       \sum_{j=n-\min(t_i,n)+1}^{n} z_{(j)}
\]
inclusively, the stated rows decode. This is the largest weight of
a monomial satisfying the channel bounds with at most \(t_i\)
positions above their respective apertures.
\end{proposition}
\begin{proof}
We include the support argument of \cite[p.~8, Proposition~4]{jets}.
A central slot of index \(r\) in \(\theta_j\) has Carnot weight at
most \(sp^r\) by Lemma~\ref{lem:action}. Hence the product row has
weight at most \(s(A_j+h_j)\) in channel \(j\).
By the same lemma, writing \(\mathrm{cen}\) for the central entry,
\[
 \theta_j(N(g_{ij}\delta_j))
 =N(\mu_j^{-1}g_{ij}\delta_j)_{\mathrm{cen}}
 =y_{ij}+\delta_{j,\mathrm{cen}}.
\]
Every arbitrary position can be tested on the entire translated
coefficient basis \(\Omega_j\), since translation is invertible on
\(\mathcal P_j\). In every
position outside the allowed arbitrary set, a residual monomial
surviving a packet test must have weight at most \(A_j\).
Indeed multiplication by the translated test adds only nonnegative
weights. Translation by a fixed central value respects the upper
weight bound \(h_j\) by the Witt addition formulas.
If every residual monomial has more than \(t_i\) positions above
their apertures, at least one such position is outside every allowed
arbitrary set. Its excess persists in the product with the test.
Thus all required residual pairings vanish. At the target this leaves
exactly the requested product test times \(I_d\).

Conversely suppose a residual has a nonzero coefficient with at
most \(t_i\) such positions after collecting equal monomials.
Use those positions as arbitrary and choose \(M=1\).
Extract precisely that central monomial with all other increment
exponents zero. Each marked position has coefficient cost at most
\(sh_j\le C_j\), and the other functionals belong to their packets.
A basis vector selecting a nonzero column now contradicts one of
the decoder identities. This proves the equivalence.

For a monomial with at most \(t_i\) marked positions, unmarked
positions cost at most \(\min(A_j,h_j)\) and a marked one can
add at most \(z_j\). Summing the largest possible increments gives
the stated formula. Vanishing through this weight rules out every
surviving coefficient. For the combinatorial maximum,
take powers of the base slot in each channel with exponents
\(\min(A_j,h_j)\) and increase those with the largest positive
increments to \(h_j\), using at most \(t_i\) increases.
\end{proof}

The total-weight test is sufficient. It can discard more
coefficients than the exact support criterion. For example, let
\(n=2\), \(t_i=0\), \(A_1=A_2=1\) and \(h_1=h_2=2\).
The square of the first base slot has total weight \(2=R_i^*\)
and is already invisible to the two-packet product since its
first weight exceeds one. With uniform
\(A_j=A\le h=h_j\) and \(t_i\le n\), the formula gives
\((n-t_i)A+t_i h\). Pineda Montoya
\cite[\S50.3, Lemma~50.2, pp.~191--194, especially p.~194]{pm}
already used this exact count before relaxing it in the uniform case.
Its improvement over the ambient degree charge in
\cite[Lemma~6.3]{oa} should be attributed accordingly.

\section{Sharp translation losses in individual Witt coordinates}
\label{sec:anisotropic-witt}

The translation estimate of \cite[Lemma~3.3, p.~15]{oa} is used
in \cite[Lemma~36.2, pp.~134--135]{pm}.
The latter estimate charges \(n+s-1\) per unit of increment weight.
We keep the leading factor in the expansion of an \(n\)-th root.
This gives different losses in the different slots. We also determine
the full set of valid linear losses for one power in one chart.

The letter \(n\) here denotes the exponent \(e\) in
Theorem~\ref{main:slot-loss}, independent of the channel count.
Let \(k\) be a field of characteristic \(p>0\), \(s\ge1\), and
\(n\ge1\) prime to \(p\). Use the \(p\)-typical Witt ring \(W_s\) of
length \(s\), the representative \([x]=(x,0,\ldots,0)\), and the
Verschiebung \(\mathsf V\), which shifts the slots to the right and discards the last one.
Throughout this section \(X,G,V,\Delta\) are independent Witt vectors
with indeterminate coordinates. Let \(Y\) denote a further tuple of
indeterminates. Write \(v_{G_0}\) for the largest power of \(G_0\)
dividing a polynomial, measured by its exponent, and put
\(v_{G_0}(0)=+\infty\). For \(F\in k[X_0,\ldots,X_{s-1},Y]\) set
\[
 b_n(F)=v_{G_0}F(G^n,Y),\qquad
 L_c(\alpha)=\sum_{j=0}^{s-1} c_j p^j\alpha_j
 \quad(c\in\mathbb R^s,\ \alpha\in\mathbb Z_{\ge0}^s).
\]
Call \(c\) admissible if for every \(F\) and \(\alpha\)
\begin{equation}\label{eq:anisotropic-jet-bound}
 v_{G_0}\left([\Delta^\alpha]F(G^n V+\Delta,Y)\right)
 \ \ge\ b_n(F)-L_c(\alpha).
\end{equation}
Powers, multiplication and addition inside the first argument use
Witt operations. Coefficient extraction uses ordinary polynomials in
the slots. The result applies to any chart by taking \(F\) to be the
polynomial in that chart.

\begin{theorem}[Translation in each slot]\label{thm:anisotropic-jet}
If \(s\ge2\) and \(n\ge2\), an admissible vector is
\[
               c_j=n+s-2-j\qquad(0\le j<s).
\]
For \(p>n+s-3\) every admissible vector dominates this one
coordinatewise. If \(n=1\) or \(s=1\), the least admissible vector
has \(c_0=n\) and \(c_j=0\) for \(j>0\).
\end{theorem}

To prove the theorem, we first give a criterion that also applies at
the smaller primes. For \(a\in\mathbb Z_{\ge0}^s\setminus\{0\}\) write
\(d=\sum_j a_j\), \(J(a)=\sum_j ja_j\). For an integer \(r\ge0\) put
\[
 C(a,r)=\binom{1/n}{d}\binom{1-nd}{r}
             \frac{d!}{\prod_j a_j!},\qquad
 \ell(a,r)=J(a)+r+v_p(C(a,r)).
\]
Here \(v_p\) is the additive valuation on \(\mathbb Q\) with
\(v_p(p)=1\) and \(v_p(0)=+\infty\). These coefficients belong to
\(\mathbb Z[1/n]\). Indeed the solution \(u\) of
\(u^n=1+z\) in \(1+z\mathbb Q[[z]]\) has coefficients
\(\binom{1/n}{d}\). Comparing successive powers of \(z\) determines
each new coefficient from the preceding ones by division by \(n\).
The other two factors are integers.

\begin{proposition}[Exact inequalities]\label{prop:anisotropic-criterion}
A real vector \(c\) is admissible precisely when
\begin{equation}\label{eq:anisotropic-region}
 c_0\ge n,\qquad
 \sum_j a_j c_j\ge nd+r-1
       \quad\text{whenever }\ell(a,r)<s.
\end{equation}
Even if one tests only \(V=1\) and weighted homogeneous \(F\) in \(X\)
alone with weights \(p^j\), the necessary inequalities are the same.
\end{proposition}

\begin{proof}
\emph{Witt arithmetic.}
Write \(I_j\) for the vectors with their first \(j\) slots zero,
and set \(I_j=0\) for \(j\ge s\).
Then \(I_iI_j\subset I_{i+j}\). When \(i+j<s\), the slot \(i+j\)
of a product of vectors in \(I_i,I_j\) is the product of their slots
\(i,j\) raised respectively to \(p^j,p^i\).
For completeness, over a perfect field a vector is
\(\sum_{i=0}^{s-1}\mathsf V^i[X_i]=\sum_i p^i[X_i^{1/p^i}]\).
This uses the Witt identity \(pU=\mathsf V(U^{(p)})\), where
\(U^{(p)}\) takes the \(p\)-th power in each slot.
Multiplying the two sums gives the formula by taking the first
possible slot. Applying it over the perfect closure of the fraction
field of the universal polynomial ring over \(\mathbb F_p\)
gives polynomial identities, hence the formulas hold over arbitrary
characteristic-\(p\) algebras. Addition in \(I_i\) adds slot \(i\)
ordinarily, by the triangular addition formula. In particular
\(p^h I_i\subset I_{i+h}\) and \(I_1^s=0\).

\emph{Sufficiency for rational vectors.}
Assume \eqref{eq:anisotropic-region} and choose a positive integer
\(Q\) such that every \(Qc_j\) is integral. Taking \(a\) to be the
\(j\)-th unit vector and \(r=0\) shows \(c_j\ge n-1\), since
\(C(a,0)=1/n\). Substitute \(G_0=t^Q\) with \(t\) indeterminate.
Set \(A=[t^Q]\), \(N=G-A\in I_1\), and
\[
 E=\sum_{j=0}^{s-1}[t]^{Qc_j}\mathsf V^j[\Delta_j].
\]
Each summand is supported on its own slot. Thus
\(E_j=t^{Qc_jp^j}\Delta_j\). Work with the coefficient rings
\[
 R=k[t,G_1,\ldots,G_{s-1},Y][[\Delta]],
 \qquad
 R'=k[t,t^{-1},G_1,\ldots,G_{s-1},Y][[\Delta]] .
\]
The injection \(W_s(R)\to W_s(R')\) is coordinatewise. In the latter
ring \(G\) is invertible. Define
\[
 Z=G(1+G^{-n}E)^{1/n}
    =G+\sum_{d\ge1}\binom{1/n}{d}G^{1-nd}E^d .
\]
This series is well defined. Modulo the \(q\)-th power of the ideal
generated by the increment slots, \(E^q\) has zero base and
\(E^{qs}=0\). Every truncation therefore uses a finite binomial
sum. The truncations are compatible and Witt operations are
polynomial in the slots, so \(Z^n=G^n+E\) in the inverse limit.

Expanding the powers of \(E\) by the multinomial theorem and using
\(G=A+N\), \(N^s=0\), gives the contributions to \(Z-G\)
\begin{equation}\label{eq:anisotropic-term}
 C(a,r)[t]^{Q(1-nd-r+\sum_j a_jc_j)}
        N^r\prod_{j=0}^{s-1}\big(\mathsf V^j[\Delta_j]\big)^{a_j}.
\end{equation}
These belong to \(I_{\ell(a,r)}\). Terms with \(\ell(a,r)\ge s\)
are zero. For the remaining terms the exponent of \([t]\)
is nonnegative by \eqref{eq:anisotropic-region}.
The expansion is still finite at each increment truncation, since
a product of \(qs\) vectors whose slots belong to the increment ideal
vanishes modulo its \(q\)-th power. We conclude \(Z\in W_s(R)\).
In slot zero only \(r=0\) and \(a=(d,0,\ldots,0)\) can contribute.
Their exponents are \(Q(1+d(c_0-n))\ge Q\), so \(t^Q\mid Z_0\).
The identity for \(Z^n\) descends by injectivity.

A polynomial \(F(G^n,Y)\) divisible by \(G_0^b\) therefore gives
\[
              t^{Qb}\mid F(Z^n,Y)=F(G^n+E,Y).
\]
The coefficient of \(\Delta^\alpha\) on the right equals the
coefficient for the unscaled increment, evaluated at \(G_0=t^Q\)
and multiplied by \(t^{QL_c(\alpha)}\). This proves
\eqref{eq:anisotropic-jet-bound} for \(V=1\), including the case
\(b_n(F)=+\infty\) by taking arbitrary integers \(b\ge0\).

To allow a multiplier, extend the coefficient field to an algebraic
closure. Every constant unit \(V\) has an \(n\)-th root. Lift a
root of \(V_0\) by correcting a unit \(u\) with
\(u\mapsto u-(u^n-V)/(nu^{n-1})\). An error in \(I_1^h\)
becomes an error in \(I_1^{2h}\) by binomial expansion, so finitely
many corrections suffice. Substitute \(G V^{1/n}\) for \(G\).
The base changes by a nonzero scalar, preserving divisibility.
The units form a dense open set of the affine space of slots over
the algebraic closure. Consequently every coefficient of too low
a \(G_0\)-power vanishes identically as a polynomial in \(V\).
This proves the required assertion over \(k\).

\emph{Necessity.}
The test \(F(X)=X_0\) at \(V=1\) and increment \(\Delta_0\)
forces \(c_0\ge n\). Suppose \(c\) is rational, \(c_0\ge n\),
and one of the other inequalities fails. Define
\[
 \lambda=\max_{\ell(a,r)<s}
       \frac{nd+r-1-\sum_j a_j c_j}{d},\qquad
 c'_j=c_j+\lambda .
\]
The maximum exists and is positive. Indeed \(r\le s-1\) and
\(\sum_{j>0}a_j\le s-1\). After writing the numerator as
\(d(n-c_0)+r-1+\sum_{j>0}a_j(c_0-c_j)\), we obtain a uniform
upper bound independent of \(d\). Hence only finitely many pairs
can reach any fixed positive value. The vector \(c'\) is rational,
satisfies all the inequalities and has \(c'_0>n\).

Apply the preceding construction with \(c'\) and a common
denominator \(Q\). Now \(Z_0/t^Q\equiv1\bmod t\).
Among the pairs attaining the maximum choose one with smallest
\(\ell=\ell(a,r)\). We have \(\ell\ge1\), since a term with
\(\ell=0\) has exponent \(Q(1+d(c'_0-n))>0\).
On reducing the coordinates modulo \(t\), only the maximizing
terms in \eqref{eq:anisotropic-term} survive. Their sum belongs
to \(I_\ell\). Since \(Z=G+(Z-G)\), the first \(\ell\) slots
of \(Z\) are unchanged modulo \(t\) and the correction in slot
\(\ell\) is the ordinary sum of those leading terms.

In detail, write \(C(a,r)=p^h u\) with \(u\) a \(p\)-adic unit
in \(\mathbb Z_{(p)}\). The slot \(\ell\) of its term modulo \(t\)
is
\[
 \bar u\, G_1^{\,r p^{\ell-1}}
             \prod_{j:a_j>0}\Delta_j^{a_j p^{\ell-j}},
\]
using the product formula for first nonzero slots and \(N_1=G_1\) whenever \(r>0\).
There can be no cancellation of this monomial. Its increment
exponents recover the tuple \(a\), and equality
\(\sum_j a_j c'_j=nd+r-1\) then recovers \(r\).
Set \(\alpha_j=a_jp^{\ell-j}\) for \(a_j>0\) and zero otherwise.
The coefficient of \(\Delta^\alpha\) in \(Z_\ell\) is nonzero
modulo \(t\).

It remains to realize this coefficient by a polynomial in \(X\).
For \(X_0\) invertible consider the principal unit
\[
             U(X)=\big([X_0^{-1}]X\big)^{1/n}
\]
whose base is one. Existence follows by the same binomial expansion
in \(I_1\). Uniqueness holds since for two candidate roots \(u_1,u_2\)
the quotient of \(u_1^n-u_2^n\) by the formal factor \(u_1-u_2\)
is a unit with base \(n\). Each slot of \(U(X)\) is polynomial
in \(X_j/X_0^{p^j}\), \(1\le j<s\). Thus for a sufficiently
large integer \(M\) with \(nM\ge p^\ell\), the expression
\[
              F(X)=X_0^M U(X)_\ell
\]
is a polynomial, weighted homogeneous of weight \(M\).
Since \(U(G^n)=[G_0^{-1}]G\), one has
\(F(G^n)=G_0^{nM-p^\ell}G_\ell\) and \(b_n(F)=nM-p^\ell\).
The polynomial identity remains valid with \(G\) replaced by \(Z\).
It gives
\[
 t^{-Qb_n(F)}F(G^n+E)
      =(Z_0/t^Q)^{nM-p^\ell} Z_\ell
      \equiv Z_\ell\pmod t.
\]
The scaled coefficient of \(\Delta^\alpha\) thus has exact
\(t\)-order \(Q b_n(F)\). Removing the scaling proves equality
in \eqref{eq:anisotropic-jet-bound} for \(c'\) at \(V=1\).
As \(L_{c'}(\alpha)-L_c(\alpha)=\lambda d p^\ell>0\), the
vector \(c\) fails the test. This proves necessity for rational
vectors.

Finally, for a real vector choose rational vectors converging
coordinatewise from above. If the real vector satisfies
\eqref{eq:anisotropic-region}, so do these rational vectors, and
their inequalities \eqref{eq:anisotropic-jet-bound} pass to the
limit for each fixed test. If it violates a constraint, a sufficiently
close upper approximation also violates it. A test failing for that
approximation fails for the original vector as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:anisotropic-jet}]
For \(s,n\ge2\), put \(c_j=n+s-2-j\). Then \(c_0\ge n\).
Since \(v_p(C(a,r))\ge0\), the condition \(\ell(a,r)<s\)
implies \(J(a)+r\le s-1\). Hence
\[
 \sum_j a_j c_j-(nd+r-1)
       =1+d(s-2)-J(a)-r\ge (d-1)(s-2)\ge0.
\]
Proposition~\ref{prop:anisotropic-criterion} proves admissibility.
For necessity take \(a\) equal to the \(j\)-th unit vector and
\(r=s-1-j\). Then
\[
 C(a,r)=\frac{(-1)^r}{n}\binom{n+r-2}{r}.
\]
If \(p>n+s-3\), this is a unit since \(n+r-2\le n+s-3\)
and \(p\nmid n\). Thus \(\ell(a,r)=s-1\), and the corresponding
constraint reads \(c_j\ge n+s-2-j\).

When \(s=1\), the only possible constraints beyond \(c_0\ge n\)
have \(r=0\) and \(a_0=d\), so \(d c_0\ge nd-1\) follows.
When \(n=1\), only \(d=1\) and \(r=0\) can give a nonzero
\(C(a,r)\). These require \(c_j\ge0\) in addition to \(c_0\ge1\).
This proves both endpoint assertions.
\end{proof}

Here and in the examples $e_j$ denotes the $j$-th coordinate unit vector. For example, at \(s=3\), \(n=2\), and odd \(p\), the exact loss is
\(3\alpha_0+2p\alpha_1+p^2\alpha_2\). A radius expressed only
in total weight can use \(n+s-2\) for \(s,n\ge2\).
Optimality here concerns a single initial valuation with no
further restrictions on the homogeneous form. Additional simultaneous
conditions on the form may change the optimal loss.
\subsection{A finite system even in small characteristic}
The index $a_0$ in \eqref{eq:anisotropic-region} appears unbounded.
A truncation of its base-$p$ expansion suffices. We give an explicit
cutoff so the assertion can be tested without an infinite search.

\begin{proposition}[Finite reduction]\label{prop:finite-loss}
For $s\ge2$, retain $c_0\ge n$ and only the inequalities with
\[
 0\le a_0<p^{s-1},\qquad J(a)+r\le s-1,\qquad \ell(a,r)<s .
\]
These define the entire admissible region. In particular it is a rational
polyhedron closed under coordinatewise increase.
\end{proposition}
\begin{proof}
Put $k=s-1$ and $b=\sum_{j>0}a_j$. Only $a_0$ can be unbounded,
since $J(a)+r\le k$. Factor the coefficient as
\[
 C(a,r)=
 \underbrace{\binom{1/n}{b}\frac{b!}{\prod_{j>0}a_j!}}_{C_b}
 \binom{1/n-b}{a_0}\binom{1-n(b+a_0)}r .
\]
All three factors are $p$-integral. For the middle one this follows
also from the next count. For any rational $x$ with denominator
prime to $p$, write $x_i$ for its least residue modulo $p^i$.
Counting multiples of $p^i$ among $x,x-1,\ldots,x-u+1$, then
subtracting $\lfloor u/p^i\rfloor$ from the denominator $u!$, gives
\[
 v_p\binom{x}{u}=\sum_{i\ge1}
    \mathbf1_{\{x_i < u\bmod p^i\}}\qquad(u\ge0).
\]
Indeed a complete block of length $p^i$ contributes one multiple,
and the final block contributes one exactly under the indicated
condition. A zero in the numerator gives an infinite sum as required.
For $a'_0=a_0\bmod p^k$ the first $k$ summands are unchanged.
For $i>k$, $a'_0\le a_0\bmod p^i$, so the valuation of the
middle factor cannot increase.

Replace $a_0$ by $a'_0$ and keep all other entries fixed, giving $a'$.
For $r=0$ the last factor is one. For $r\ge1$, its numerator,
a product of $r$ consecutive integers, is unchanged modulo $p^k$.
The difference of the binomial coefficients has valuation at least
$k-v_p(r!)\ge k-r+1$ since
$\sum_{i\ge1}\lfloor r/p^i\rfloor<r$.
If $\ell(a,r)<s$, the valuation of the original last factor is at
most $k-J(a)-r\le k-r$, so its valuation is unchanged. The first
factor did not change. Therefore $a'\ne0$ implies
$\ell(a',r)\le\ell(a,r)<s$. The constraint for $a'$ implies that
for $a$ by adding $(a_0-a'_0)c_0\ge(a_0-a'_0)n$.
If $a'=0$, the new last factor is $\binom1r$, so $r\ge2$ is
impossible by the valuation comparison. For $r=0,1$ the desired
inequality follows directly from $c_0\ge n$. This proves sufficiency.
The reverse implication is restriction of the list. All remaining
inequalities have nonnegative integer normal vectors and integer
right sides, proving the geometric assertion.
\end{proof}

\begin{example}[A fractional minimum]\label{ex:smallp}
For $(p,n,s)=(2,3,3)$ the least admissible vector is $(4,5/2,2)$.
Indeed $(a,r)=(e_0,2),(2e_1,0),(e_2,0)$ give coefficients
$1,-1/9,1/3$, respectively, where $e_j$ denotes a coordinate unit vector.
Each has $\ell=2$. Their inequalities are $c_0\ge4$, $2c_1\ge5$
and $c_2\ge2$. Conversely the candidate's slack in the inequality
for $(a,r)$ equals
\[
             1+a_0-a_1/2-a_2-r .
\]
For $r=0$, $a_1+2a_2\le2$ suffices. For $r=1$, $a_2=0$ and
$a_1\le1$. The only negative case is $(e_1,1)$, whose coefficient
$-2/3$ gives $\ell=3$, so it imposes no condition. For $r=2$,
$a_1=a_2=0$ and $a_0\ge1$. Larger $r$ cannot occur.
This verifies the minimum, including the half-unit loss in the middle
slot.
\end{example}

\begin{proof}[Proof of Theorem~\ref{main:slot-loss}]
Theorem~\ref{thm:anisotropic-jet} gives the claimed large-characteristic
and endpoint vectors. Proposition~\ref{prop:anisotropic-criterion}
gives necessity and sufficiency at every remaining prime, and
Proposition~\ref{prop:finite-loss} reduces the inequalities to a finite
list. Example~\ref{ex:smallp} computes the stated exceptional minimum.
\end{proof}

\section{Limitations and open problems}\label{sec:limits}
The results apply to the two-label local decoder. They do not give
a height bound for the rational \(abc\) problem. In
\cite[\S6.3]{oa} there can be many labels and their integer
coordinates are fixed before choosing a sufficiently large prime.
Distinct fixed integers then already differ in slot zero.
Writing \(\Pi=p^{s-1}\), a fixed positive aperture fraction
\(\alpha\) gives \(A=\lfloor\alpha q\Pi\rfloor\) with fixed positive
integer \(q\). At slot zero the condition \eqref{eq:slot} becomes
\(2A+1\le p\), which fails eventually when \(s\ge3\).
A higher digit can then participate below the interpolation budget.
Theorems~\ref{thm:A}--\ref{thm:D} leave this regime open. Also open here are the
general weighted optimum with \(n>m\) at positive \(u_j\), and a
formula covering every characteristic with surplus channels.

\section{Code and reproducibility}\label{sec:code}
The companion software and the accompanying manuscript sources
are collected in \cite{WittDeposit}, version 3.0.0.
The deposit DOI is \href{https://doi.org/10.5281/zenodo.25311007}{10.5281/zenodo.25311007}.
The archive contains the three deterministic
programs below in its \texttt{jets} directory. The reported runs used
CPython 3.12.16, NumPy 2.3.5 and a CPU. From that directory run
\texttt{python -B replay.py} with assertions enabled. This compares
the outputs byte for byte with the supplied logs. No random seeds,
external data, floating-point tolerances or GPU operations are used.

In addition, \path{extension/reinstated.py} checks the binomial valuations
against the digit count and verifies the finite list for
Example~\ref{ex:smallp} using rational arithmetic.
\subsection{Scalar last-slot tests}
The accompanying \texttt{check.py} verifies the scalar restriction
in which only the last central slot varies, both centres in normalized
coordinates are \(0,1\), and \(A_j=u_jP\).
Choose \(d=d_{\rm pr}=1\), target zero, \(S_{01}=S_{02}=S_{11}=1\),
\(S_{12}=0\). Thus \(\EE_0=\{1\}\), \(\EE_1=\{0\}\).
All degrees in this calculation are divided by \(sP\).
For an exponent vector \(e\) put
\(\omega(e)=|\{j:e_j>u_j\}|\).
Within the individual cutoffs \(2u_j+1\) and total degree at most
\(D'\), the coefficients of the row minus its requested monomial
must vanish when \(\omega(e)\le a\) at zero. At one, orders \(r\) with
\(\omega(r)\le b\) must vanish in the row itself.
The matrix from free coefficients \(e\) to these orders \(r\) is
\(\prod_j\binom{e_j}{r_j}\) modulo \(p\), by expanding at one.
The script compares its rank with the rank after adjoining all
columns for requested tests. Equality is equivalent to solvability
for every output. Orders of total degree above \(D'\) contribute
zero automatically. Below \(\sum_j u_j\) the highest requested
monomial is already unavailable at zero.

The program uses modular integer elimination and tests feasibility at
the asserted minimum and failure one degree below. It also tests
the loss of feasibility when every cutoff drops by one in cases
of equal apertures. The run in \texttt{checks.log} covers 489 parameter
choices. The first 409 comprise 236 cases at \(p=11\), eight pairs
at \(p=19\) with \(u=1,\ldots,8\), and 165 tight cases at \(p=2,3,5\).
The remaining checks comprise all 52 unordered pairs of orders below
\(p\) for \(p=2,3,5,7\), 27 tight cases with prices \(3,1,2\)
and a six-channel case with \(p=2\), \(k=2<m=3\). The weighted
tests replace the total degree cutoff by the price-weighted one.

\subsection{Full length-two packets}
The independent program \texttt{masks.py} expands the four low
coordinates directly by the length-two Witt laws. It uses the same
scalar probes with \(a=b=0\), and centres zero and a vector with
only slot \(r\) equal to one. Except in the final case, channel
\(j\) has mask entries \((j,1),(1,p-1),(j,1)\) at positions
\(12,23,13\), respectively. The final case uses the identity.
The script expands \(g\delta\), then subtracts the product of the
low \(12\) entry and the high \(23\) entry in position \(13\)
as in Lemma~\ref{lem:action}. All increment monomials of small
weight at most \(A\) are retained, including noncentral terms.
For each label form the coefficient matrix on every row monomial
of total Carnot weight at most the proposed bound. Stack the two
matrices vertically. Append the columns of requested test restrictions
at zero with zero blocks at one. Equality of ranks before and after
appending is equivalent to the existence of all decoder rows.
The log \texttt{masks.log} records the two ranks for each bound.
\begin{center}
\begin{tabular}{@{}cccccrr@{}}
\toprule
\(p\)&\(A\)&\(r\)&\(n\)&Minimum \(D'\)&Ranks at \(D'-1\)&Ranks at \(D'\)\\
\midrule
2&2&1&1&12&21, 22&22, 22\\
2&3&1&1&14&47, 48&48, 48\\
3&4&1&1&20&77, 78&78, 78\\
3&1&0&1&6&7, 8&8, 8\\
3&1&0&2&6&30, 32&32, 32\\
2&1&0&1&4&6, 8&8, 8\\
\bottomrule
\end{tabular}
\end{center}
These degrees use Carnot units. The last line independently tests
Example~\ref{ex:slot}.

\subsection{Direct interpolation ranks}
The program \texttt{rectangles.py} independently tests
Lemma~\ref{lem:rect} by growing a column basis in increasing total
degree. For each monomial \(x^{e_1}y^{e_2}\) the two blocks at order
\((i,j)\) are the indicator of \((e_1,e_2)=(i,j)\) and
\(\binom{e_1}i\binom{e_2}j\) in \(\kk\). The first degree for which the
rank reaches \(2(U_0+1)(V_0+1)\) is compared with the formula
only after it has been computed. The script uses Python integers
with the two individual caps in the lemma. The file
\texttt{rectangles.log} covers all 118 pairs \(0\le U_0\le V_0<p\)
for \(p=2,3,5,7,11\), including 51 with \(U_0+V_0\ge p\).
These tests concern the simultaneous interpolation map. They
overlap the scalar examples in their choices of orders.
All finite checks apply only to the specified inputs.
The proofs are independent of the programs.

\clearpage
\section{Provenance and attribution}
The packet model and masked translation follow OpenAI \cite{oa}.
The separation argument, probe compatibility and the boundary example
come from \cite{jets}. Hexagon lists Floris Alderliefste as contributor.
The manuscript itself credits GPT-6.3 Astra (OpenAI) and states that
there was no human check. The degree calculations used here extend
that framework via rectangular interpolation and the functionals in
Lemma~\ref{lem:phi}. The two-variable Lefschetz background is
discussed in \cite{nick} and the ungraded block sizes in \cite{gpx}.
ChatGPT and Codex assisted substantially with deriving the results,
drafting and checking the proofs, and preparing and running the
programs. The author is responsible for the manuscript.
Independent human review and formal verification remain pending.
No claim of exhaustive priority is made.

\end{document}